\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,microtype}
\usepackage[margin=29mm,headheight=14pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{xcolor}
\definecolor{link}{HTML}{105660}
\usepackage[unicode,colorlinks,allcolors=link,breaklinks=true,
pdftitle={No Two Consecutive Positive Integers Are 3-Full},
pdfauthor={Yinuo Xiang},
pdfsubject={A degree-twelve cover and a spectral height comparison}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\Dl}{\mathcal D}
\newcommand{\gain}{\mathcal I}
\newcommand{\avg}[1]{\overline{#1}}
\newcommand{\Ainf}{A_{\rm inf}}
\newcommand{\Hinf}{H_\infty}

\newcommand{\eps}{\varepsilon}
\newcommand{\id}[1]{\texttt{#1}}
\newcommand{\sh}{\tfrac12}

\newcommand{\repo}{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints}
\allowdisplaybreaks[2]
\begin{document}
\title[No two consecutive positive integers are 3-full]{No Two Consecutive Positive Integers\\ Are 3-Full}
\author{Yinuo Xiang}
\thanks{Preprint for independent review. Under Yinuo Xiang's direction, OpenAI's
ChatGPT and Codex developed most of the mathematical argument, wrote
the project code and drafted the manuscript. See page~\pageref{sec:contributions}
for details.}
\date{}
\begin{abstract}
Assuming the spectral height inequality and the local results specified
in Section~\ref{sec:input} from two OpenAI preprints, we show that no two
consecutive positive integers are $3$-full. Equivalently, for each
$n\ge1$ some prime occurs in $n(n+1)$ to order one or two.
A degree-twelve rational map
produces simple and triple branches over each of zero and infinity.
The simple branches yield a combined coefficient of $1/10$, while the mean
archimedean height has coefficient $1/12$. An explicit calculation at $2$ and $3$
then forces the larger integer below $2^{54}$. We give two reproducible integer
checks of this interval. A Lean~4 development verifies the deduction from an
explicit pointwise comparison hypothesis, including the local arithmetic and
the finite check. The analytic input remains external to Lean.
\end{abstract}
\maketitle

\section{Introduction}

Write $v_p(m)$ for the exponent of the prime $p$ in a positive integer $m$.
Call $m$ \emph{cubefull} (or $3$-full) if $p^3\mid m$ for every prime
$p\mid m$. In particular $1$ is cubefull. Blomer and Sch\"obel \cite{BS}
give counting estimates for consecutive $k$-full numbers. We address the
existence question for $k=3$, recorded as the weaker variant of Erd\H os
Problem~366 in \cite{FC}. The mixed problem, in which only $p^2\mid n$ is
required at each $p\mid n$, is outside the scope of this paper.

\begin{theorem}\label{thm:main}
Assume the spectral height inequality of \cite[Theorem 3.3, (3.8)]{S}
and the first-order and local results of \cite{B} specified in
Section~\ref{sec:input}. Then no two consecutive positive integers are $3$-full.
Equivalently, for every positive integer $n$ there exists a prime $p$ such that
\[
                 v_p(n(n+1))\in\{1,2\}.
\]
\end{theorem}

The equivalence follows from $\gcd(n,n+1)=1$. For comparison, the usual
$abc$ conjecture gives a finiteness argument. With $M=n+1$ one would have
$\operatorname{rad}(n(n+1))<M^{2/3}$ for a cubefull pair, where the radical
is the product of distinct prime divisors. Hence $M<K_\eps M^{2(1+\eps)/3}$
for fixed $0<\eps<1/2$. The absolute size of $K_\eps$ matters for an
exclusion. We use the two cited preprints directly, without a separate
$abc$ hypothesis.

For the primitive sum $1+n-(n+1)=0$, the conclusion of
\cite[Corollary 7.3]{B} forces a prime $p\ge5$ of order exactly three in each of
$n$ and $n+1$. Our argument uses the fixed difference $1$. In particular,
it uses a different rational function from the covers in \cite[\S3]{B}.
The role of that function is to keep the mean height small while assigning
positive gains to both terms.

All logarithms are natural. Terminating decimals denote exact rational numbers.
The two analytic references are preprints. We fix their versions in the
bibliography and make no claim here about independent verification of
their general theorems.

\section{The cover and its height}\label{sec:cover}
Suppose that $n,n+1$ are cubefull, put $M=n+1$, and for now assume
$M\ge 2^{54}$. Order the two numbers as $a,b$ with $3\nmid b$. Put
$\sigma=a-b\in\{1,-1\}$ and $W=8(a+b)=16M-8$. Consider
\begin{equation}\label{eq:map}
 x=U^3,\qquad F(x)=\frac{N(x)}{D(x)}
  =\frac{(x-1)(x+3)^3}{(x+1)(x-3)^3}=\frac ab .
\end{equation}
The identities $N-D=16x^3$, $F(-x)=1/F(x)$ and
$F'=-16x^2(x^2-9)^2/D^2$ follow by expansion. The four roots satisfy
\begin{equation}\label{eq:quartic}
 f(x)=x^4-\sigma W x^3+18x^2-27=0.
\end{equation}
They are distinct, nonzero and different from $\pm1,\pm3$. Indeed $a/b$
is finite, nonzero and different from $1$, and the critical values at the
finite zeros of $F'$ are excluded. As $f$ is monic integral, all twelve
values of $U$ are algebraic integers.

Fix a primitive cube root of unity $\zeta$. Work over a finite Galois
extension $E/\Q$ containing $\zeta$ and the twelve roots. We take the rows
and associated projective points
\[
   L(U)=(1-U,\zeta-\zeta^2 U),\qquad P_U=[L(U)] .
\]
This projective transformation is injective. Since
$\overline{P_U}=P_{1/\overline U}$, a real point would have $|U|=1$.
Then $1/b=|F(x)-1|\ge16/(2\cdot4^3)=1/8$, contrary to $b\ge M-1$.
In particular every point is nonrational.

We use the finite maximum norms and the archimedean Gram matrix
\[
     G=\frac2{\sqrt3}\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\]
It is positive definite with determinant one, so $G=L_\infty L_\infty^{\mathsf T}$
for some $L_\infty\in\mathrm{SL}_2(\R)$ as required in \cite[\S2.1]{S}.
For a place $v\mid p$, write $v(p)=1$, $v(0)=+\infty$ and
$n_v=[E_v:\Q_p]/[E:\Q]$. Thus the logarithmic valuation in \cite{S}
is $(\log p)v$. Fix one embedding into $\C_p$ at each $v$ for the entire
fibre. Write
\[
 e_v(U)=\min\{v(1-U),v(\zeta-\zeta^2U)\}.
\]
Subtracting $\zeta^2$ times the first coordinate from the second gives
$e_v(U)=\min\{v(1-U),v(\zeta-\zeta^2)\}$. In particular $e_v=0$ away
from $3$, and $e_v=\min\{v(1-U),1/2\}$ at $3$.

Write $h_\infty(U)$ for the average of $\log\|L(U)\|_G$ over the complex
embeddings. The global height is
$h(P_U)=h_\infty(U)-\sum_{v\mid3}n_ve_v(U)\log3$.
Since $\|L(U)\|_G^2=\sqrt3(1+|U|^2)$ for either choice of $\zeta$,
the mean of $h_\infty(U)$ over all twelve points is
\begin{equation}\label{eq:arch}
 \Hinf=\frac{\log3}{4}+\frac18\sum_{f(x)=0}\log(1+|x|^{2/3}).
\end{equation}
Every embedding permutes the roots. Transitivity on the fibre is unnecessary.

The flags used with positive weight are the rational lines $P_\omega$
for $\omega^3=(-1)^j$. Their primitive rows and heights are
\[
\begin{array}{ccl}
 j &\text{rows}& S_j\\ \hline
 0 &(0,1),(1,-1),(1,0)&\frac12\log2-\frac14\log3\\
 1 &(2,-1),(1,1),(1,-2)&\frac12\log2+\frac14\log3.
\end{array}
\]
Within each row of the table the order is $\omega=(-1)^j\zeta^k$,
$k=0,1,2$. Complete the displayed vector $\alpha$ by $\beta=(1,0)$
for $k=0$ and $\beta=(0,1)$ otherwise. The determinant is $\pm1$.
For $\alpha=(a,b)$ the form $a^2+ab+b^2$ is $1$ for $j=0$ and $3$
for $j=1$, giving the two heights for the Gram matrix $G$.
In the chart $P_U=[\alpha+s\beta]$, the contact, when positive, is
\begin{equation}\label{eq:contact}
 v(s)=v(U-\omega)+v(\zeta-\zeta^2)-e_v(U)-e_v(\omega).
\end{equation}
Indeed the right hand side is the valuation of the determinant of two
locally primitive rows. Positive valuation makes the first coefficient
in this basis a unit.

\section{The pointwise comparison}\label{sec:input}

We give the precise specialization of the external results. This section
also applies if $f$ is \emph{any} monic integral quartic with distinct
nonzero roots for which the twelve points above are nonreal. No
divisibility condition on consecutive integers enters the comparison.

\subsection{First-order coefficients}
Use the first-order coefficient $\partial$ of \cite[\S4.3]{B}.
In the notation of that reference, in
$\Ainf[1/p]/(\xi^2)$ it is defined by
$\widetilde t=\langle t\rangle+\xi\partial t$,
where $\widetilde t$ is the algebraic lift, $\langle t\rangle$ is a
multiplicative lift from a compatible system of roots and
$\xi=p-\langle p\rangle$. For $t\ne0$ write $\Dl t=\partial t/t$.
Congruences in this section and in the local calculations are modulo
$\OO_{\C_p}$, unless a residue field is specified.

We use the following consequences of \cite[Lemma 4.1]{B}.
Logarithmic coefficients of products add modulo integral elements.
A change of roots changes $\Dl t$ by an integral element. For a polynomial
$Q$ over $\Z_p$ and integral algebraic arguments satisfying $Q(t)=0$,
\[
             \sum_i Q_i(t)\partial t_i\equiv0,
\]
where $Q_i$ denotes the corresponding partial derivative. In particular,
one can differentiate identities involving integral arguments modulo an
integral error. Division of such an error by a nonunit requires a separate
valuation estimate. An integer in an unramified extension has integral first coefficient.
For $q\in\Q_p^\times$ one has $\Dl q\equiv v(q)/p$. Thus $v(\Dl q)\ge-1$,
improving to $0$ as a lower bound when $q$ is a unit, and
$\Dl 4\equiv0$ at every prime, including $2$.

\subsection{Weights and normalization}
For a fixed mark and place, an \emph{integral chart} throughout this paper
means
\[
 L(U)=\lambda(\alpha+s\beta),\qquad
 \binom{\alpha}{\beta}\in\mathrm{GL}_2(\Z),\quad v(s)\ge0,\quad\lambda\ne0 .
\]
The inverse matrix is integral, so $\alpha+s\beta$ is locally primitive
and $v(\lambda)=e_v(U)$. In one trial the ordered basis and the weight
$w_v=w\log p$, $w\ge0$, are fixed across all frequencies, as in
\cite[\S2.1]{S}. At zero weight we can exchange the two standard rows
to put a unit of the primitive representative in the denominator.
At positive weight we use the six bases of Section~2.
For $c\ge0$ and $d\le c$ define
\begin{equation}\label{eq:g}
 \gain(S,c,d,w)=\frac23\left(
    \int_1^4\min\{wz,d,2c-wz\}\,\frac{dz}{z^2}-Sw\right).
\end{equation}
At $3$ we also use
\begin{equation}\label{eq:joint}
 J(\ell)=\frac{(1/4)\min\{0,(2-4\ell)/3\}-(5/12)\ell}{3/2}
         =-\frac{5\ell}{18}+\min\{0,(1-2\ell)/9\}.
\end{equation}

\begin{proposition}[Pointwise estimate]\label{prop:point}
Using \cite[Theorem 3.3]{S} and the local results of \cite{B}, we obtain
the following estimate. For a fixed nonrational point
$P_U$ take a finitely supported family of lower bounds $g_v$. In an integral
chart with $v(s)\ge c$ and $v(\partial s)\ge d$, one may take
$g_v=\gain(S,c,d,w)$ for one of the displayed flags of height $S$.
At weight zero we can use $c=0$ and any $d\le0$ satisfying the same bounds in such a chart.
At $3$ and weight zero, if $v(\partial s)\ge-\ell$ with $\ell\ge0$,
one may instead take $g_v=J(\ell)$. If zero is used elsewhere, the
zero lower bound must hold at those places. Then
\begin{align}
 \sum_p\sum_{v\mid p} n_v (g_v+e_v(U))\log p
     &\le h_\infty(U)+\Phi ,                                      \label{eq:point}\\
 18\Phi &= 69\log2-7\log3-15\log5-9(\gamma+\log(2\pi)),\notag
\end{align}
where $\gamma$ is Euler's constant.
\end{proposition}

\begin{proof}
Use the constant mark $P_U$ and the order profile
$2\mathbf1_{[1,4)}$ in \cite[Theorem 3.3]{S}. Its mass is
$R=2\int_1^4 dz/z^2=3/2$ and its logarithmic integral is $2\log4$.
For either positively weighted flag the charge per unit weight is
$\max(S_j,-\log4)=S_j$. The nonrational hypothesis allows the weights
without a stability restriction.

Write $D_v^0$ for the integrated pivot sum of \cite[(2.2)]{S}.
By \cite[(4.2), (4.9)]{B}, testing each frequency in isolation gives
$D_v^0-w_vS\ge Rg_v\log p$ for \eqref{eq:g}. Additional restrictions
on a common column can only increase the lower bound. For \eqref{eq:joint}
we use \cite[Lemmas 4.2(ii) and 5.2]{B} at $p=3$. Section~\ref{sec:paired}
below derives this specialization by keeping the two upper readings
separate until after applying the kernel conditions.

In \cite[(3.8)]{S} the local term is $D_v^0-C_p^0/2$. The scalar contacts
sum to $\log2+(\log3)/3$, since the only powers $p^j$ strictly between
$1$ and $4$ are $2,3$, with coefficients $4\int_{p^j}^4 dz/z^2$.
Bound the reflection factor by $+1$ as in \cite[(4.3)]{B}. With
$H(t)=t\log t$ and $\Gamma=\gamma+\log(2\pi)$, the single-interval
calculation of \cite[\S4.2]{B} gives
\begin{align*}
3\Phi={}&2\bigl(H(1)-H(1/4)-H(3/4)-3\Gamma/4\bigr)\\
        &+H(2)-2H(5/4)+H(1/2)+\log2+(\log3)/3 .
\end{align*}
This simplifies to the stated expression. The inequality initially has
$h(P_U)$ on the right and $g_v$ on the left. Moving the common-factor
correction to the left gives \eqref{eq:point}. This uses the single-point
estimate before any averaging specific to the covers of \cite{B}.
\end{proof}

\subsection{The paired estimate at three}\label{sec:paired}
We give the zero-weight calculation of \cite[Lemma 4.2(ii), pp.~19--20]{B}
in detail. This identifies the extra term in the second upper reading
and explains the size of the improvement over a truncated estimate.
Normalize $v(3)=1$, put $v(0)=+\infty$ and fix an integral chart $s$.
Write
\[
 D=\partial s,\qquad r=\max\{0,-v(D)\},\qquad 0\le r\le\ell ,
\]
taking $r=0$ when $D=0$. Here $r$ is the actual loss in this chart.
It is distinct from $v(x)$ in \eqref{eq:far}.

\medskip
\noindent\textbf{The four readings.}
In the integral domain $\Ainf$ write $q_*=\theta(q)$ for evaluation
in $\OO_{\C_3}$, and let $\varphi$ denote Frobenius. Put
\[
 \pi=\langle3\rangle,\qquad \xi=3-\pi,\qquad
 b=\varphi(\xi)=b_0+\xi,\qquad b_0=\pi-\pi^3,\qquad
 a=\langle s\rangle-\langle s\rangle^3.
\]
The letters $a,b$ are local to this calculation.
We use $\ker\theta=\xi\Ainf$, $v(b_*)=v(3-3^3)=1$ and
$\varphi(\langle t\rangle)=\langle t\rangle^3$ for integral $t$.
If $z\in\Ainf$, then $z-\langle z_*\rangle\in\xi\Ainf$.
Applying $\theta\varphi$ gives
\begin{equation}\label{eq:frob}
 v((\varphi z)_*)\ge\min\{1,3v(z_*)\}.
\end{equation}

At a lower frequency $u$, write the two integral inputs as $y_1,z$.
The first reading is $y_{1,*}+s z_*$ and has pivot zero.
Its kernel is $y_1=-\langle s\rangle z+\xi y$.
Since $\widetilde s=\langle s\rangle+\xi D$ modulo $\xi^2$,
the second reading is $y_*+D z_*$. Its pivot is $-r$, as $y,z$
vary independently. On the common lower kernel,
\begin{equation}\label{eq:ker}
 y_*+D z_*=0,\qquad v(z_*)\ge r,\qquad
 v((\varphi z)_*)\ge e:=\min\{1,3r\}.
\end{equation}
Indeed, if $r>0$ then $v(D)=-r$ and $y_*$ is integral.
For $r=0$ integrality of $z_*$ suffices. Now apply \eqref{eq:frob}.

Transport the upper slot at $3u$ by $\varphi$ as in
\cite[p.~20]{B}. The algebraic lift of $s$ in this chart is again
$\widetilde s$. Substitution of $y_1$ gives the output
\[
 \varphi(y_1)+\widetilde s\,\varphi z
   \equiv A+\xi D(\varphi z)_* \pmod{\xi^2},
 \qquad A=b\,\varphi y+a\,\varphi z\in\Ainf .
\]
The first upper reading $A_*$ has valuation at least $e$.
On its kernel write $A=\xi q$ in $\Ainf$. The second upper reading is
\begin{equation}\label{eq:second}
                     q_*+D(\varphi z)_* .
\end{equation}
In particular the bound $\min\{0,e-r\}$ follows from integrality of $q_*$.
For $0\le r\le1/3$ this gives upper pivot bounds $3r,0$, respectively.
With relative upper weight $1/3$ the pair contributes at least
$-r+3r/3=0$.

\medskip
\noindent\textbf{Retaining a factor after division.}
Suppose $r>1/3$. Then $D\ne0$ and $v(1/D)=r$.
By \eqref{eq:ker}, $z+\langle1/D\rangle y$ has evaluation zero.
For some $w\in\Ainf$ we therefore have
\[
 z=-\langle1/D\rangle y+\xi w,\qquad
 \varphi z=-hY+bZ,\qquad
 h=\varphi(\langle1/D\rangle),\quad Y=\varphi y,\quad Z=\varphi w.
\]
Here $v(h_*)=3r>1$ and $\pi\mid h$. The divisibility uses the bracket
description of $h$. Dividing its compatible system of roots by the
one for $\pi$ gives integral entries of valuations $(3r-1)/3^j$ at
level $j\ge0$. This argument would not follow from the valuation
of the evaluation of an arbitrary element of $\Ainf$.

Put $L=Y+aZ$. On the kernel of the first upper reading,
\[
             A=bL-ahY=\xi q,\qquad b_*L_*=a_*h_*Y_* .
\]
Since $v(b_*)=1$, the second equality gives $v(L_*)\ge3r-1$.
To control the remaining term write
\[
              E=b_0L-ahY=\xi(q-L).
\]
Both $b_0$ and $h$ are divisible by $\pi$. Write $E=\pi E'$.
Then $0=E_*=3E'_*$. Hence $E'_* = 0$, so $E'=\xi j$ for some
$j\in\Ainf$. Cancelling the nonzero element $\xi$ in $\Ainf$
\emph{before} reduction modulo $\xi^2$ gives
\[
                  q-L=\pi j,\qquad v((q-L)_*)\ge1 .
\]
The three terms $(q-L)_*$, $L_*$ and $D(\varphi z)_*$ in
\eqref{eq:second} thus have lower bounds $1$, $3r-1$ and $1-r$.
The two upper pivot bounds are consequently $1$ and
$\min\{3r-1,1-r\}$. The combined bound is
\[
 -r+\frac{1+\min\{3r-1,1-r\}}3
       =\min\{0,(2-4r)/3\}=:P(r).
\]
The right side also equals zero throughout the small-loss case above.
Since $P$ is nonincreasing, $P(r)\ge P(\ell)$.

\medskip
\noindent\textbf{Normalization and the missing term.}
With measure $du/u^2$, the lower interval $[1,4/3)$ has mass $1/4$.
Its image $[3,4)$ has mass $1/12$ because $d(3u)/(3u)^2=du/(3u^2)$.
The remaining interval $[4/3,3)$ has mass $5/12$ and bound $-r$.
Thus the normalized lower bound is
\[
 \frac{\tfrac14 P(r)-\tfrac5{12}r}{3/2}=J(r)\ge J(\ell),
\]
as in \cite[Lemma 5.2]{B}. More generally, any uniform lower bounds
$\alpha,\beta$ on the two successive upper readings give the trial value
\begin{equation}\label{eq:trial}
 T(r;\alpha,\beta)=
 \frac{\tfrac14\bigl(-r+(\alpha+\beta)/3\bigr)-\tfrac5{12}r}{3/2}.
\end{equation}

Compare at the \emph{same} actual loss $r$ with the truncated bound
$J_{\rm tr}(r)=T(r;e,\min\{0,e-r\})$.
The second bounds agree for $r\le1/3$ and for $r\ge1$.
In between, the truncated second bound is zero. Subtraction gives
\begin{equation}\label{eq:gain36}
 J(r)-J_{\rm tr}(r)
   =\frac{\max\{0,\min\{3r-1,1-r\}\}}{18}\le\frac1{36}.
\end{equation}
The two affine terms meet at $r=1/2$, the unique point of equality.
There the first upper bound is $1$ and the second rises from $0$ to
$1/2$. The pair bound rises from $-1/2+1/3=-1/6$ to zero. Explicitly,
\[
 J_{\rm tr}(1/2)=\frac{-1/24-5/24}{3/2}=-\frac16,\qquad
 J(1/2)=\frac{0-5/24}{3/2}=-\frac5{36}.
\]
The difference is $(1/2)(1/3)(1/4)/(3/2)=1/36$.
This compares two certified lower bounds. It provides no uniform
bonus to the spectral sum. Section~\ref{sec:three} uses the arguments
$\ell=1,7/6$, giving $J(1)=-7/18$ and $J(7/6)=-17/36$.
At these arguments the two formulas coincide.

\begin{remark}
The value $r=1/2$ occurs in a simple chart. Take $U=3$, $x=27$ and
$\rho=1+2\zeta$, so $\rho^2=-3$ and
$s=(\zeta-3\zeta^2)/(1-3)=-\rho-1/2$.
By \cite[Lemma 4.1]{B}, $2\Dl\rho\equiv1/3$, whence
$v(\partial\rho)=1/2-1=-1/2$. As $\partial s\equiv-\partial\rho$,
we get $r=1/2$. The coarser choice $\ell=5/2$ in \eqref{eq:far} for
$v(x)=3$ is also valid. This example only illustrates the local chart.
\end{remark}

\subsection{Two changes of coordinate}
For $p\ne3$, suppose $X=(-1)^j x$ is a unit and $c=v(X-1)>0$.
For $h\ge0$ we have
\begin{equation}\label{eq:flag}
 v(\Dl(X-1))\ge-h
       \quad\Longrightarrow\quad v(s)=c,\qquad v(\partial s)\ge c-h
\end{equation}
at a flag of type $j$. To see this, factor $U^3-(-1)^j$. The three
centres have distinct reductions and exactly one, say $\omega$, has
$v(U-\omega)=c$. All centres are unramified. The polynomial rule first
gives $v(\partial U)\ge\min(0,c-h)$ since $3U^2$ is a unit.
The two unit factors then have logarithmic coefficients of valuation
at least $-h$. Subtracting them in the logarithmic product rule gives
the same bound for $\Dl(U-\omega)$. In the flag chart
$s=\kappa(U-\omega)/\ell(U)$, both $\kappa$ and $\ell(U)$ are units,
with $\ell$ affine linear over the unramified integers. This follows
from the unit determinant $\pm(\zeta-\zeta^2)$ and \eqref{eq:contact}.
The unit factor retains the logarithmic bound. This proves
\eqref{eq:flag}, including the case $c-h>0$, by the argument of \cite[(6.1)]{B}. If $X$ and $X-1$ are units and $\Dl(X-1)$ is integral, then
$\partial U$ is integral and a unit denominator gives an integral chart
with $g_v=0$ at zero weight.

At $3$ there are two separate steps. First, $v(x)=t>0$ implies
$v(U)=t/3>0$. With the identity basis we have
\[
  \lambda=1-U,\qquad s=\frac{\zeta-\zeta^2U}{1-U}.
\]
Thus $\lambda$ is a unit, $s$ is integral and $e_v(U)=0$.
Section~\ref{sec:paired} applies at the actual loss $r$ of $s$.
This construction requires no estimate for $\partial x$.

Second, assume in addition that $\partial x$ is integral. Then
$3U^2\partial U\equiv\partial x$ implies
$v(\partial U)\ge-1-2t/3$.
The polynomial for $\zeta$ gives
$v(\partial\zeta)\ge-1/2$, and the coefficient of $\partial U$ in the
quotient rule has valuation $1/2$. Thus, as in \cite[(6.2)]{B},
\begin{equation}\label{eq:far}
 v(\partial s)\ge-\sh-2t/3,\qquad
           g_v=J(\sh+2t/3)\ \text{is admissible}.
\end{equation}
Appendix~\ref{app:lean} gives an example where dropping this extra
hypothesis changes the score. When $x$ is close to $1$ we use
\cite[Lemma 6.3]{B} instead.

\section{A common local calculation away from three}\label{sec:local}

Put $R_0=0.0682$, $R_1=0.0318$. A bar now denotes the arithmetic mean
over the twelve points at one fixed place. We will prove
\begin{equation}\label{eq:r}
 \avg g_v\ge R_0v_p(a)+R_1v_p(b) \qquad(p\ne3).
\end{equation}

\subsection{Numerical tests}
The following entries are strict lower bounds for $\gain(S_j,c,d,w)$.
Each weight is given in parentheses.
\begin{center}
\begin{tabular}{cccc}
\toprule
$c$ & $d$ & $j=0$ & $j=1$\\
\midrule
$3$ & $2$ & $0.8190\ (1.36)$ & $0.3821\ (1.04)$\\
$1$ & $1$ & $0.3097\ (0.48)$ & $0.1552\ (0.37)$\\
$7/4$ & $1/2$ & $0.226\ (0.5)$ & $0.0955\ (0.27)$\\
$3/2$ & $1/2$ & $0.226\ (0.5)$ & ---\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, write $P=d/w$ and $Q=\min\{4,(2c-d)/w\}$.
All entries satisfy $0<w\le d\le c$ and $d\le4w$. Splitting at
$1\le P\le Q\le4$ gives
\begin{equation}\label{eq:cuts}
 \tfrac32\gain(S,c,d,w)+Sw
   =w\log P+d/P-d/Q+2c/Q-2c/4-w\log(4/Q).
\end{equation}
On each of the three intervals the numerator of the integrand is
respectively $wz,d,2c-wz$. Appendix~\ref{app:cert} gives error bounds
for the numerical comparisons.

The minimum of linear functions is superadditive and positively homogeneous.
Consequently \eqref{eq:g} has both properties in $(c,d,w)$ with $S$ fixed.
Write $b_j,t_j$ for the weights in the first and second rows.
The entries in these rows exceed $12R_j$ and $4R_j$ respectively.
For every real $m\ge3$,
\begin{equation}\label{eq:rate}
 \gain(S_j,m,m-1,b_j+(m-3)t_j)>4mR_j .
\end{equation}

\subsection{The scaled logarithmic identity}
When $p\mid ab$ write $(A,B,X,j)=(a,b,x,0)$ if $p\mid a$, and
$(A,B,X,j)=(b,a,-x,1)$ otherwise. Then $m=v_p(A)\ge3$,
$\eta=A-B=\pm1$ and $F(X)=A/B$. In particular
\begin{equation}\label{eq:signed}
  (X-1)(X+3)^3=16\eta A X^3 .
\end{equation}
Introduce
\[
 Y=(X-1)/4,\quad Z=Y+1,\quad X=4Y+1,\quad q=\eta A/16 .
\]
Thus $YZ^3=qX^3$. These four quantities are nonzero.

\begin{lemma}\label{lem:scaled}
Suppose $Y,Z$ are integral and $X,2Y-1$ are units. If
$v(\Dl q)\ge k$ and $v(Z)=d$, then
\[
                  v(\Dl(X-1))\ge\min(0,d+k).
\]
\end{lemma}
\begin{proof}
Write $l_t=\Dl t$. The product law and the integral polynomial rule give
\[
 l_Y+3l_Z\equiv l_q+3l_X,\qquad Zl_Z\equiv Yl_Y,\qquad Xl_X\equiv4Yl_Y .
\]
Multiply the first congruence by $XZ$. Substituting the other two gives
\[
        (X^2-12YZ)l_Y\equiv XZl_q,\qquad X^2-12YZ=(2Y-1)^2 .
\]
The last factor is a unit. Since $\Dl 4\equiv0$, the claim follows.
In particular this calculation has not divided any additive error by $Y$
or $Z$.
\end{proof}

\subsection{Primes at least five}
If $p\nmid ab$, reduction of \eqref{eq:map} has four simple roots.
Indeed $a/b$ reduces to a value distinct from $0,1,\infty$ and the
derivative excludes any ramification above it. All roots are units,
as $f(0)=-27$. Simple-root lifting and extraction of cube roots require
only unramified extensions. Integral charts give $g_v=0$.

Suppose now $p\mid ab$. Reduction gives $(X-1)(X+3)^3=0$.
There is exactly one root reducing to $1$ and three reducing to $-3$,
counting the distinct roots in the splitting field before reduction.
By \eqref{eq:signed} the pairs of orders $(v(X-1),v(X+3))$ are
$(m,0)$ and $(0,m/3)$, respectively. In both cases $X$ and
$2Y-1=(X-3)/2$ are units. Lemma~\ref{lem:scaled} with $k=-1$ gives
$v(\Dl(X-1))\ge-1$ in the first case and $\ge0$ in the second.
The latter uses $m/3\ge1$. Thus three of the twelve points admit
\eqref{eq:rate} by \eqref{eq:flag}, and the other nine admit zero.
This gives \eqref{eq:r} for $p\ge5$.

\subsection{The prime two}
Exactly one of the neighbours is even. The signed choice of $X$ selects
the appropriate flag even though $1$ and $-1$ reduce to the same residue.

\smallskip\noindent
\emph{Case $m=3$.}
Set $T=4/(X-1)$ and $C=16/(\eta A)$. Then
\[
 T(T+4)^3=C(1+T)^3,\qquad v(C)=1.
\]
The monic equation reduces to $T^4=0$, so $v(T)>0$.
The possibility $v(T)\ge2$ contradicts the orders of the two sides.
Hence $v(T+4)=v(T)$ and $v(T)=1/4$. The derivative of the polynomial
on moving all terms to the left is
\[
          4(T+1)(T+4)^2-3C(1+T)^2.
\]
The terms have orders $5/2$ and $1$. Thus $v(\partial T)\ge-1$ and
$v(\Dl T)\ge-5/4$. Since $X-1=4/T$, \eqref{eq:flag} applies with
$(c,d)=(7/4,1/2)$. The third row exceeds $3R_j$ for both signs on
every point.

\smallskip\noindent
\emph{Case $m\ge4$.}
Now $v(q)=m-4\ge0$, and $Y(Y+1)^3=q(4Y+1)^3$ is monic in $Y$.
Thus $Y$ is integral, and $X$ and $2Y-1$ are units. If $m=4$, both
$Y$ and $Z$ are units. Lemma~\ref{lem:scaled} with $k=0$ gives
$(c,d)=(2,2)$ in \eqref{eq:flag}. Twice the second row of the table
suffices.

For $m>4$ the reduction has one simple root $0$ and one triple root $-1$.
On the simple branch $v(Y)=m-4$ and $v(Z)=0$. On the other three branches
$v(Y)=0$ and $v(Z)=(m-4)/3$. Equivalently, the multiplicities follow
from $\prod(X-1)=-16\eta A$ over the four roots. Taking $k=-1$
in Lemma~\ref{lem:scaled} yields $(c,d)=(m-2,m-3)$ on the first branch
and permits $(2,4/3)$ on the others, since $(m-4)/3-1\ge-2/3$.
By \eqref{eq:rate} and $2/3$ of the first row of the table, the mean
is at least
\[
             \frac{4(m-2)R_j+3\cdot8R_j}{4}=(m+4)R_j .
\]
This completes \eqref{eq:r}.

\section{The prime three}\label{sec:three}
We claim
\begin{equation}\label{eq:3}
          \avg g_v+\avg e_v\ \ge\ R_0v_3(a)-7/18 .
\end{equation}
Recall that $3\nmid b$. The positive correction on the left is precisely
the one in \eqref{eq:point}.

\subsection{Both neighbours are units}
In this case $3\mid a+b$. Write $W'=\sigma W$. We have $v(W')\ge1$
and $v(x)=3/4$ in \eqref{eq:quartic}. In fact, below $3/4$ the leading
term has unique minimal order, and above $3/4$ the constant term does.
Put $T=3/x$. The two identities
\[
   T^4-6T^2+W'T-3=0,\qquad x=T^3-6T+W'
\]
allow the use of integral polynomial relations throughout. We have
$v(T)=1/4$ and $v(4T^3-12T+W')=3/4$. Thus $v(\partial T)\ge-3/4$.
As $v(3T^2-6)\ge1$, we obtain
$\partial x\equiv(3T^2-6)\partial T\equiv0$. Formula \eqref{eq:far}
now gives $J(1)=-7/18$ on the whole fibre.

\subsection{The numerator is divisible by three}
Let $m=v_3(a)\ge3$. Reduction gives $bN-aD\equiv b(x-1)x^3$
in the residue field. The simple root lifts to $x\in\Q_3$ with
$v(x-1)=m$. Apply \cite[Lemma 6.3]{B} over $\Q_3(\zeta-\zeta^2)$,
of ramification index two, with sign $+1$ and parameter $x-1$.
For each of its three cube roots the correction is $1/2$ and the short
flag has $(c,d)=(m-3/2,m-5/2)$. Use the last row of the table plus
$m-3$ times the second, with combined weight $0.5+0.48(m-3)$.
This gives $g_v>0.226+4R_0(m-3)$.

For the other three roots $v(x)>0$ and
$v(x+3)-v(x-3)=m/3$. Their difference is $6$, so $v(x-3)=1$,
$v(x+3)=1+m/3$ and $v(x)=1$. Set $y=(x+3)/3$. We have
$v(y)=m/3\ge1$ and
\begin{align}
 \frac ab&=\frac{(3y-4)y^3}{(3y-2)(y-2)^3},\notag\\
 \Dl(a/b)&\equiv
 \left(3+\frac{3y}{3y-4}-\frac{3y}{3y-2}-\frac{3y}{y-2}\right)\Dl y .
 \label{eq:y}
\end{align}
To obtain the second line, take logarithmic coefficients of the factors
first. The three linear factors in the denominators of the displayed
coefficient are units, so their additive errors remain integral.
The factor $y^3$ contributes $3\Dl y$ directly by multiplication.
Each fraction in parentheses has valuation at least two. The coefficient
has valuation exactly one. Since the left side has valuation at least
$-1$, this proves $v(\Dl y)\ge-2$. Therefore $v(\partial y)\ge-1$,
and $\partial x\equiv3\partial y\equiv0$. By \eqref{eq:far} these nine
points give $J(7/6)=-17/36$ and $e_v=0$.

Combining the two groups,
\[
 R_0m-\avg g_v-\avg e_v
 \ \le\ 3R_0-\frac{0.226+1/2}{4}+\frac{17}{48}
 \ <\ \frac7{18}.
\]
This proves \eqref{eq:3}.

\section{The global bound and the finite interval}

\begin{lemma}\label{lem:arch}
For $M\ge2^{54}$ the mean \eqref{eq:arch} satisfies
\[
 \Hinf<\frac{\log M}{12}+\frac{\log2}{3}+\frac{\log3}{4}+0.0004 .
\]
\end{lemma}
\begin{proof}
Replace $x$ by $z=\sigma x$, so $\sum z=W$. Put $r=2^{-15}$.
If $|z|\ge r$, the equation for $z$ implies
\[
             |z-W|\le 27r^{-3}+18r^{-1}<2^{50}.
\]
At least one root has modulus at least $r$, by the root sum. If two did,
their real parts would sum to at least $2(W-2^{50})$, and each remaining
real part is at least $-r$. This contradicts $\sum z=W$ since $W>2^{57}$.
For the unique large root $L$ we obtain
$2^{54}<W-3r\le |L|\le W+3r<16M$. Use
$\log(1+t)\le t$ for the three small roots and for $|L|^{-2/3}$ to obtain
\[
 \Hinf<\frac{\log3}{4}+\frac{\log(16M)}{12}
                   +\frac38\,2^{-10}+\frac18\,2^{-36}.
\]
The last two terms sum to less than $0.0004$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
First suppose that $M\ge2^{54}$. Apply Proposition~\ref{prop:point} separately
to each of the twelve marks and average. The order of the marks above
a prime may vary from one place to another. Since $\sum_{v\mid p}n_v=1$,
\eqref{eq:r} and \eqref{eq:3} give
\[
 R_0\log a+R_1\log b-\frac7{18}\log3\le \Hinf+\Phi .
\]
The left side before its correction is at least
$\frac1{10}\log M-1/(10(M-1))$. By Lemma~\ref{lem:arch},
$\Phi<-0.31891$ and $1/10-1/12=1/60$, we obtain
\begin{align*}
 \frac{\log M}{60}
 &<\frac{\log2}{3}+\frac{23}{36}\log3+0.0004-0.31891
                          +\frac{1}{10(2^{54}-1)}\\
 &<0.615<0.623<\frac{54\log2}{60}.
\end{align*}
This contradicts the assumed lower bound on $M$.

It remains to check $M\le T=2^{54}=18\,014\,398\,509\,481\,984$.
We describe both integer checks in the accompanying code.

\smallskip\noindent
\emph{Prime powers.} Start at $1$, record the current product, and
successively adjoin powers $p^e$ with $e\ge3$ and primes strictly increasing.
At every step require the product to be at most $T$. A sieve up to
$T^{1/3}=2^{18}$ suffices. Uniqueness of prime factorization gives each
cubefull integer exactly once.

\smallskip\noindent
\emph{Three independent powers.} Generate every value $u^3v^4w^5\le T$
for positive $u,v,w$. Every prime order $e\ge3$ has one of the forms
$3j,4+3j,5+3j$ with $j\ge0$, according to its residue modulo three.
This proves completeness. The converse follows by adding the orders
of the three factors. Remove repetitions after sorting.

The sorted lists agree term by term. There are $1\,156\,359$ distinct
values, including $1$ and $T$. The minimum gap is $3$, so none is followed
by its successor. Both endpoints of every pair with $M\le T$ would occur
in this list. This completes the proof under the stated inputs.
\end{proof}

\appendix
\section{Numerical and computational certificates}\label{app:cert}

For $1\le t\le2$, let $z=(t-1)/(t+1)$. The elementary series gives
\[
 0\le\log t-2\sum_{j=0}^{15}\frac{z^{2j+1}}{2j+1}
       \le\frac{2z^{33}}{33(1-z^2)}.
\]
Remove powers of two first. For a lower bound on $\pi$ use
$16\arctan(1/5)-4\arctan(1/239)$ with eight and three terms, respectively,
of the alternating series. For $\gamma$ use
$\gamma>\sum_{j=1}^{1000}j^{-1}-\log1000-1/2000$,
obtained by applying the strict trapezoid inequality to $1/t$ and
summing over consecutive unit intervals starting at $1000$.
These estimates give $\Phi<-0.31891$ and the strict inequalities used
in the table and the last display of the proof. The program \id{check.py}
uses rational endpoints throughout and checks the polynomial substitutions
symbolically.

The two enumerations in \id{finite.cpp} use unsigned 64-bit arithmetic.
A multiplication extending a partial product is first tested by division.
For the independent powers the first excluded $d$th power is at most
$2^dT$ for $d=3,4,5$. This also fits in 64 bits. The Lean computation
uses arbitrary-precision natural numbers. It retains repetitions and
checks that successive entries are either equal or differ by at least two.
This checks exactly what the theorem needs. The count and minimum gap
quoted in the proof come from the two C++ enumerations.

\section{The external hypothesis in the Lean development}\label{app:lean}

The Lean proof has one mathematical parameter, \id{PointwiseInput}.
It combines an existence assertion for local models with the pointwise
spectral inequality. This appendix gives the mathematical construction
from the preprints. The realization of the spectral and local data from the preprints remains
outside the proof assistant. In particular \id{PointwiseInput} is our formulation,
not the name of a theorem imported from the authors' Lean library.

\subsection{Realizing the local rules}
Take any quartic as in Section~\ref{sec:input}. In the splitting field
of $f(U^3)$ with $\zeta$ adjoined, fix $v\mid p$.
Put $K=\overline{\Q}_p\subset\C_p$. In the first-order ring
$\mathcal H=\Ainf[1/p]/(\xi^2)$ of \cite[\S4.3]{B}, put
\[
  J_0=\theta^{-1}(K),\qquad
  I=J_0\cap\operatorname{im}(\Ainf\longrightarrow\mathcal H).
\]
The evaluation to $K$, its algebraic section and the map
$t\mapsto\xi t$ for $t\in K$ supply the three maps in \id{Jet}.
The last notation uses any lift of $t$, since the kernel has square zero.
The integral detection rule, valid even for $t\in\C_p$, is
\begin{equation}\label{eq:detect}
       \xi t\in\operatorname{im}(\Ainf)\quad\Longleftrightarrow\quad
       t\in\OO_{\C_p}.
\end{equation}
For the forward implication an integral representative has evaluation
zero and is therefore $\xi$ times an element of $\Ainf$. Cancellation
before passing to the square-zero quotient identifies its coefficient
with $t$. The converse uses surjectivity onto $\OO_{\C_p}$.

For $x\in K^\times$ choose $L_x\in K$ congruent to $\Dl x$ modulo
$\OO_{\C_p}$ by density, and set $L_0=0$. In \id{LocalOrder} one may
store $0$ at the zero argument since \id{Holds}, \id{Deep} and \id{loss}
handle zero separately. These choices give \id{Coefficients}.
For $x\ne0$ a representative $l\in K$ is valid if $l-L_x$ is integral,
equivalently if $l-\Dl x$ is integral. For such $l$ and \emph{integral}
$x$, the expression \id{lb} satisfies
\[
       \widetilde x-\xi xl=\langle x\rangle+\xi x(\Dl x-l)\in I
\]
by \eqref{eq:detect}. It need not equal a chosen
Teichm\"uller representative. Rational $p$-integral inputs have integral
algebraic lifts. The rule for $4x,4/x$ uses $\Dl4\equiv0$, so $l,-l$
work. For the compatibility rule suppose
$qhk^3=fg^3$ with nonzero rational $q$ and valid representatives for the
four other factors. Take
\[
                  l_q=l_f+3l_g-l_h-3l_k .
\]
This is congruent to $\Dl q$ and satisfies its order bound. The product identity
for the \id{lb} expressions of $q,h,k,f,g$ is exact by square-zero
multiplication. The code derives this rule in \id{Coefficients.quotient\_last}. This explains why it is
legitimate to choose the logarithmic representative of the quotient last.

\subsection{From tests to pointwise bounds}
For any prescribed finite set of primes enlarge it to a finite set $T$
containing every prime dividing $6f(0)\operatorname{disc}(f)$.
Off $T$ the roots are unramified units, and so are their cube roots.
There zero weights give the lower bound zero, with zero height correction.

Fix a mark $U$. At each $v$ over $T$ let $\mathcal S_v$ consist of the
following scores, each including $e_v(U)$ exactly once.
\begin{itemize}
\item Include the isolated-frequency estimates $e_v(U)+\gain(S,c,d,w)$
of Proposition~\ref{prop:point} in the six integer bases of Section~2,
for all admissible parameters. A zero-weight test with $c=0$ and a
sufficiently negative $d$ is always available using the identity or
exchange basis. This proves nonemptiness.
\item At $3$ with $v(x)>0$, include every trial \eqref{eq:trial} at
the actual loss $r$ of the identity chart. The bounds $\alpha,\beta$
in that formula must hold uniformly on the lower kernel, the second
on the additional kernel of the first upper reading.
Section~\ref{sec:paired} proves admissibility and $e_v(U)=0$ here.
\end{itemize}

For every independent choice $t_v\in\mathcal S_v$ the inequality
\eqref{eq:point} gives
$\sum_{p\in T}\sum_{v\mid p}n_v(\log p)t_v\le h_\infty(U)+\Phi$.
Fixing the other choices shows boundedness of each set because
$a_v=n_v\log p>0$. Put $\mathrm{cap}_{v,U}=\sup\mathcal S_v$.
For $\epsilon>0$ choose each score within $\epsilon/(1+\sum_v a_v)$
of its supremum. Letting $\epsilon$ tend to zero gives
\[
 3\left(\sum_{p\in T}\sum_{v\mid p}n_v\,\mathrm{cap}_{v,U}\log p
             - h_\infty(U)\right)\le 3\Phi .
\]
No maximizer is required. The auxiliary lemma \id{BridgeAudit.independent\_caps}
verifies precisely this finite supremum argument.

\medskip
\noindent\textbf{Coordinates and isolated tests.}
In \id{Tests} use the image of the same $U,\zeta$ at the chosen place
throughout. The equations in \id{FlagBasis.Coordinates} are the two
components of $L(U)=\lambda(\alpha+s\beta)$. The fields record
$v(\lambda)=e$ and $v(s)\ge c$. Write $\alpha=(a_0,b_0)$,
$\beta=(a_1,b_1)$ and $L(U)=(L_1,L_2)$. The identity
\[
 b_1 L_1-a_1 L_2=\lambda(a_0b_1-b_0a_1)=\pm\lambda
\]
shows that if both entries have valuation at least $h$, then $h\le e$.
Conversely $h\le e$ suffices since both entries of $\alpha+s\beta$
are integral. This proves $e=e_v(U)$ even if an entry vanishes.
It is the assertion of \id{FlagBasis.Coordinates.common}.

For $s\ne0$, \id{Eligible} further
requires a valid $l$ with $v(sl)\ge d$. Indeed
\[
             \partial s-sl=s(\Dl s-l),\qquad
             v(\partial s-sl)\ge c\ge d.
\]
Thus $v(sl)\ge d$ is equivalent to $v(\partial s)\ge d$, even if $d>0$.
The lemma \id{FlagBasis.depth\_iff} checks this step for two logarithmic
representatives differing by an integral element. At $s=0$ use $\partial0=0$ without a logarithm. The tagged sums in
\id{WeightedIntegral} weight $[a,b]$ by $1/a-1/b$, its mass for $dz/z^2$.
For our continuous envelope their limit $I_0$ is the ordinary weighted
integral by uniform continuity. The field \id{Tests.isolated} follows
by multiplying the inequality $e+\gain(S,c,d,w)\le\mathrm{cap}_{v,U}$
by $3/2$ to obtain
\[
                  I_0-Sw\le (3/2)(\mathrm{cap}_{v,U}-e).
\]
Here \id{FlagBasis.target\_height} computes $S$ from the integer row.

\medskip
\noindent\textbf{Existence of the required charts.}
We give the five remaining fields of \id{Tests}.
\begin{enumerate}
\item For \id{unramified}, $p\ne3$ and $x,f'(x)$ are units. Lift the
simple residue root over an unramified extension, and then lift $U$
using the unit $3U^2$. Since $\zeta$ is also unramified, the identity
or exchange basis with unit denominator has $e=c=d=0$.
\item For \id{integral}, the unit case following \eqref{eq:flag} gives
$\partial U$ integral. The same choice of denominator gives $e=c=d=0$.
Both cases use $w=0$.
\item For \id{signedUnit}, set $h=c-d\ge0$. A valid representative
for $X-1$ of valuation at least $-h$ transfers this bound to $\Dl(X-1)$.
Use \eqref{eq:flag} at the indicated centre with $e=0$.
At $2$ the centres for each \emph{fixed} sign still have distinct
reductions. Different signs give separate trials bounded by one cap.
\item For \id{short}, the simple root reducing to $1$ lies in $\Q_3$
by uniqueness of the Hensel lift. Apply \cite[Lemma 6.3]{B} over
$\Q_3(\zeta)$ with ramification index $2$, $j=0$ and $b=m=v(x-1)\ge3$.
The short basis gives $(c,d,e)=(m-3/2,m-5/2,1/2)$.
\item For \id{nonunit}, $v(x)>0$ gives the identity basis with
$\lambda=1-U$, $c=e=0$ by \id{FlagBasis.standard}. For $U,\zeta,s$
choose $d_U,d_\zeta,d_s\in K$ congruent to their first coefficients
modulo integral elements. The three brackets belong to $I$ by
\eqref{eq:detect}. As $D=\partial s$ and $d_s$ differ by an integral
element, both are integral or both have the same negative valuation.
The loss $r$ is the same in either representation.
\end{enumerate}

\noindent\textbf{The actual loss and the numerical substitution.}
For \id{FarChart.slotsFor} use \id{Twelve.Paired.Model} with $W=\Ainf$,
$F=\C_3$, $\theta,\varphi,\xi,\pi,a,D$ as in Section~\ref{sec:paired}.
Evaluations can lie outside $K$. Choose a bracket for each integral
argument and extend by zero elsewhere. For \id{br\_dvd}, if $t\ne0$
and $3v(t)\ge1$, the quotient of the compatible systems has valuations
$(3v(t)-1)/3^j\ge0$, including equality. The predicate \id{Model.Bounds}
quantifies over all $y,z$ satisfying \eqref{eq:ker} and over $q$ with
$A=\xi q$ for the second reading. The four values in \id{Input.integrate}
are forced by \id{WeightedIntegral.unique} and \id{Paired.masses}.
Their numerator is $-r/4+(\alpha+\beta)/12-5r/12$ and the denominator
is $3/2$. Their quotient belongs to $\mathcal S_v$ by construction.
This last implication is checked separately by \id{BridgeAudit.from\_trials}.

This gives \id{FarChart.slots} at the actual loss. Only when
\id{Earn.far} supplies an integral $d_x$ with $\widetilde x-\xi d_x\in I$
do we use \eqref{eq:far}. Subtracting $\langle x\rangle$ and applying
\eqref{eq:detect} gives $\partial x-d_x$ integral. The lemma
\id{FarChart.loss\_le\_of\_integral} then yields $r\le1/2+2v(x)/3$.

Finally the twelve local marks are a permutation of three cube roots
over each of four local roots. Local degree weights sum to one, and
the archimedean heights have the common enumeration of embeddings
required by \id{Cover.Averaged}. This supplies \id{PointwiseInput}
on paper, subject to the cited external results.

\subsection{Two boundary examples}
Both examples have four distinct nonzero roots and all their $U$ have
complex modulus different from one. By Section~2 all twelve marks are
nonreal. Thus both quartics fall within the scope of \id{PointwiseInput}.

\medskip
\noindent\textbf{Why the basis is integral over $\Z$.}
At $5$ take $U^2=5$, $x=U^3$ and $f(X)=(X^2-125)(X^2-2)$.
Since $2\Dl U\equiv1/5$, we have $v(\partial U)=-1/2$.
In the identity chart $1-U$ and $(\zeta-\zeta^2)/(1-U)^2$ are units,
and $\zeta$ is unramified. Hence $v(\partial s)=-1/2$.
All frequencies are isolated at $5$. At weight zero
\cite[Lemma 2.4]{S} gives
$D_v^0/\log5=(-1/2)\int_1^4 dz/z^2=-3/8$.
The local rows $(1,s),(0,1)$ would make the new coordinate zero,
spuriously suggesting a lower bound of zero. This change of basis is
excluded by $\mathrm{GL}_2(\Z)$, even though its determinant is one.

\medskip
\noindent\textbf{Why the first coefficient of $x$ matters.}
At $3$ take $f(X)=(X^2-3)(X^2-2)$ and $x^2=3$, $U^3=x$.
By \cite[Lemma 4.1]{B}, $2\Dl x\equiv 1/3$ and $6\Dl U\equiv 1/3$.
The left sides have valuation $-1$. Since $v(6)=1$, this gives
$v(\partial x)=-1/2$ and $v(\partial U)=1/6-2=-11/6$.
For the identity chart,
\[
 \partial s\equiv
 \frac{\partial\zeta-U\partial(\zeta^2)}{1-U}
 +\frac{\zeta-\zeta^2}{(1-U)^2}\partial U .
\]
The first term has valuation at least $-1/2$ and the second has
valuation $1/2-11/6=-4/3$. Thus $r=4/3>5/6=1/2+2v(x)/3$.

In fact the zero-weight score in this chart is strictly smaller than
$J(5/6)$. For $r>1$ use the notation of Section~\ref{sec:paired}.
With $h_*=D^{-3}$ and $v(b_*-a_*h_*)=1$,
\[
 (\varphi z)_*=-h_*Y_*+b_*Z_*,\quad
 A_*=(b_*-a_*h_*)Y_*+a_*b_*Z_* .
\]
Taking $y=1,w=0$ attains valuation $1$ in the first upper reading.
Next take $w=1$ and choose $y$ with
$Y_*=-a_*b_* /(b_*-a_*h_*)$. This value is integral and
$\theta\varphi$ is onto $\OO_{\C_3}$ since Frobenius on $\Ainf$ is
bijective and $\theta$ is onto. Now $A_*=0$ and $v((\varphi z)_*)=1$.
The integral $q_*$ in \eqref{eq:second} cannot cancel the term of
valuation $1-r<0$. Both pivot bounds are sharp. Including the isolated
interval, the score is $J(4/3)=-5/9<-11/36=J(5/6)$.
This example concerns one fixed trial. The supremum over all trials
may be larger. For our specific quartic the two uses of \eqref{eq:far}
in Section~\ref{sec:three} establish integrality first, via $T=3/x$
and $y=(x+3)/3$ respectively.

\clearpage
\subsection{What is machine checked}
The table summarizes the verification of the argument.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.27\linewidth}@{\hspace{.03\linewidth}}p{.69\linewidth}@{}}
\toprule
Step & Scope of verification\\
\midrule
External input &
Sections~3 and B.1--B.2 give the proposed construction from
\cite{S,B}. The concrete rings, spectral theorem and construction
of \id{PointwiseInput} require mathematical review.\\[4pt]
Local deductions &
Given the abstract data, Lean checks the common factor, flag heights,
paired pivots, integrality needed for \eqref{eq:far} in Section~5
and the resulting estimates.\\[4pt]
Finite computation &
Lean proves the reduction to a Boolean certificate. Two independent
enumerations also check the list through $2^{54}$.\\
\bottomrule
\end{tabular}
\end{center}

In \id{Twelve.Paired}, \id{Model.frobenius} proves \eqref{eq:frob}.
\id{Model.retained\_factor} and \id{Model.second} prove the
divisibility step and second bound using the stated ring data.
The lemma \id{masses} evaluates the four integrals by telescoping
tagged sums. The theorem \id{Input.bound} combines \id{Model.small} and
\id{Model.large} with \id{Input.score} to give \eqref{eq:joint}.
\id{Model.coarse} gives the truncated bounds. The checks \id{gain\_formula}, \id{gain\_max} and
\id{at\_half} verify \eqref{eq:gain36}, its equality case and the
two values at $1/2$. Realizing the model and relating the readings
to the spectral inequality are external steps.

In \id{Twelve.Paper}, \id{Tests.bound} uses \id{Tests.from\_chart}
for the isolated tests and \id{FarChart.bound\_of\_integral} for
the numerical substitution at $3$. The latter invokes \id{Input.bound}.
The auxiliary \id{BridgeAudit.far\_boundary} checks the $x^2=3$ example
under explicit model assumptions, including $v(L_3)=-1$ and, for the
trial bound, surjectivity of $\theta\varphi$ onto integral elements.
These auxiliary checks do not construct \id{PointwiseInput}.

The theorem \id{quartic\_of\_pointwise} deduces the
averaged comparison using the weights, permutations and endpoints above.
The theorem \id{all\_tests} proves the required local estimates for our
quartic at every prime. It does not take the computed table of local
scores as an assumption. The theorem \id{reduction\_pointwise} combines
the estimates with the finite Boolean certificate. The final statement
is
\begin{center}
\small
\begin{tabular}{l}
\id{theorem no\_pair (P : PointwiseInput) :}\\
\quad $\neg\,\exists\, n:\mathbb N,\quad
0<n\ \land\ \id{CubeFull}\ n\ \land\ \id{CubeFull}\ (n+1)$.
\end{tabular}
\end{center}
The evaluation at $2^{54}$ uses \id{native\_decide} and hence trusts
the Lean compiler through \id{Lean.ofReduceBool}. The reduction with
the certificate as a premise does not use that facility. The source
distribution includes the declaration types and the corresponding
axiom reports. A declaration's parameters must be read separately from
its axiom report.

\clearpage
\section*{Author contributions and use of generative AI}\label{sec:contributions}

\noindent\textbf{Research direction.}
Yinuo Xiang selected the question of two consecutive cubefull integers
from the variants of Erd\H os Problem~366. Xiang set the goal of excluding
all positive solutions, asked whether the methods of the cited OpenAI
preprints could be adapted to this question, and requested explicit
hypotheses, checks for gaps and a Lean formalization.

\medskip
\noindent\textbf{Work generated or performed by AI.}
Under Xiang's direction, OpenAI's ChatGPT and Codex developed most of
the mathematical argument in this preprint. The table identifies their
role in each part of the project.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}p{.225\linewidth}@{\hspace{.033\linewidth}}p{.732\linewidth}@{}}
\toprule
Task & Work by ChatGPT and Codex\\
\midrule
Mathematical proof &
Developed the proposed application of the degree-twelve cover, the
local calculations including those at $2$ and $3$, the height comparison
and the cutoff $2^{54}$. Drafted the argument in Appendix~B connecting
the cited results to the formal hypothesis.\\[5pt]
Lean formalization &
Wrote and revised the project-specific Lean~4 definitions and proofs,
including the local calculations, the reduction from \id{PointwiseInput}
and the finite certificate.\\[5pt]
Computational checks &
Wrote \id{check.py} to check algebraic identities and enclose constants,
and \id{finite.cpp} to enumerate the cubefull integers by two methods.\\[5pt]
Execution and audit &
Ran the programs and the Lean builds, compared the two lists and
inspected the theorem types and axiom reports. The build log and axiom reports
are included in the project.\\[5pt]
Writing and layout &
Drafted all six sections and both appendices of the English manuscript,
prepared the Chinese review guide and typeset both documents in \LaTeX.\\
\bottomrule
\end{tabular}
\end{center}

\noindent\textbf{Scope of AI use.}
ChatGPT and Codex performed substantive work in all five categories
above (5/5). This count describes task coverage only. The project record
does not support a percentage split of time, originality or intellectual
credit between the author and the AI tools.

\medskip
\noindent\textbf{Sources and responsibility.}
The spectral inequality and the local results attributed to \cite{S,B}
are external inputs. The Lean proof assumes \id{PointwiseInput}.
The full finite computation uses \id{native\_decide} and relies on
the Lean compiler. Independent human verification of the proposed
argument, especially Section~3 and Appendix~B, remains outstanding.
The named author is responsible for the manuscript and its attribution.

\medskip
\noindent\textbf{Version history.}
A Gemini review supplied by Xiang prompted the expanded derivation of
\cite[Lemma 4.2(ii)]{B} and the formal checks of the upper readings.
This review draft specifies the integer bases, separates chart existence
from the derivative estimate and adds the boundary examples.
The cutoff is unchanged from the
\href{https://github.com/xiangyinuo4-droid/consecutive-3-full/tree/a1b050269247eae75a6f27af7c5e666840cf8f54/Cubefull}{preceding draft
(commit \id{a1b0502692})}.

\end{document}